\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,fancyhdr,titlesec,xcolor}
\definecolor{ink}{HTML}{15364B}
\definecolor{link}{HTML}{13566A}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={What execution time reveals about liquidity in automated market makers},
 pdfauthor={Beh Coulibaly and Idriss Olivier Bado},pdfdisplaydoctitle=true]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .4ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.9ex plus .4ex minus .3ex}{.75ex}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathcal F}

\newcommand{\G}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\law}{\operatorname{Law}}
\newcommand{\I}{\mathsf I}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.5}{22}\selectfont\bfseries\color{ink}
What execution time reveals about liquidity\\[2pt]
in automated market makers\par}
\vspace{.85em}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}cc@{}}
{\large Beh Coulibaly} & {\large Idriss Olivier Bado}\\[2pt]
{\small\href{mailto:beh.coulibaly@etu.univ-amu.fr}{\nolinkurl{beh.coulibaly@etu.univ-amu.fr}}} &
{\small\href{mailto:idriss-olivier.BADO@etu.univ-amu.fr}{\nolinkurl{idriss-olivier.BADO@etu.univ-amu.fr}}}
\end{tabular*}
\end{center}
\begin{quotation}
\small\noindent
\textbf{Abstract.}
Two markets can have the same distribution of execution delays and yet
give a router very different information through the execution date.
We show that any bounded randomized stopping time with an atomless law
admits arbitrarily close stopping times with exactly that law whose
values determine the stopped path of a continuous adapted process.
For mixed laws we identify the decision problem at the atoms.
In a family of constant-product markets with $d$ liquidity factors, the
minimum sum of mean timing displacement and routing regret has order
$N^{-2/(d+2)}$ for $N$ timestamp cells. For small Brownian shocks we
derive the value of a signal uniformly over stopping rules, including
orders at a route entry threshold. On a stable set of active routes,
Gaussian reverse water-filling gives the sharp information bound in a
shrinking execution window. At an entry threshold we exhibit a reversal.
Of two clocks with identical delay laws, the one that makes the timestamp
more valuable gives a smaller gain from observing reserves.
\end{quotation}
{\small\noindent\textit{Keywords.} Distribution-constrained stopping, value of information,
optimal routing, automated market makers, quantization, stochastic delay.\par}

\section{Introduction}

An order arrives when two routes offer the same marginal output.
By the time it executes, liquidity may have moved in either direction.
A router that knows only the execution date can still learn which route
improved if the execution rule responds to the market. How much can it
learn if the entire distribution of execution times is fixed?

We consider a single order. A policy chosen at submission maps the
observations available at execution to a split of that order. We compare
a fixed split, a policy using the execution time alone, and a policy
using current reserves. The policy is evaluated immediately before the
swaps. The delay is measured from the arrival of the order. The execution rule is known, the policy cannot change that rule,
and the policy has no access to future prices. Optimizing over execution
rules with the same law describes the range of information compatible
with a delay distribution.

For a first example, suppose half the orders execute at date one
and the rest at date two. A fair coin generates this distribution.
So does deferring execution precisely when a Brownian liquidity shock
at date one is positive. The date tells the router the sign of the first
shock in the second market. Section~\ref{sec:example} evaluates both
rules on the same three routes, together with the rule that reverses
the sign test.

\subsection{Related work and contribution}

The fixed-reserve allocation in Coulibaly~\cite[Sections 3.4 and 4.2]{Thesis}
provides our starting point. Angeris et al.~\cite{Angeris} formulate
routing through a network of constant function market makers as a convex
optimization problem in the absence of fixed costs. Xi and Moallemi~\cite{Xi}
compare routing benchmarks computed from current and lagged pool states.
Cartea and S\'anchez-Betancourt~\cite{Cartea} study stochastic latency in
optimal execution. Bergault, Hafsi and S\'anchez-Betancourt~\cite{Bergault}
allow traders to influence delays through priority fees. We hold the law
of the delay fixed and vary its dependence on liquidity.

The possibility that a stopping time contains a filtration's past is
classical. Falkner, Stricker and Yor~\cite[Corollary 2.2]{FSY} construct
rich stopping times within a prescribed interval. Bayraktar and
Miller~\cite{BM} and Beiglb\"ock et al.~\cite{BEES} study stopping
problems with a prescribed time distribution. Beiglb\"ock and
Lacker~\cite{BL} develop approximation results for adapted processes and
randomized stopping times. Our first theorem imposes three requirements
simultaneously. The timestamp must determine the observed past, its law
must be preserved exactly, and the modified time must approximate a given stopping
time in $L^1$ on a common extension that preserves the original process
and stopping time.

An exact real-valued date permits arbitrarily fine distinctions. We
therefore impose two different limits on observation. The first is a
finite number of timestamp cells and a cost of moving an order in time.
The second is a mutual information budget on the dependence between a
stopping time and a Brownian path. The first leads to a sharp approximation
rate. The second identifies which linear combinations of marginal outputs
are worth observing. We also quantify the effect of a route that is just
about to receive a positive allocation.

\section{What a prescribed execution law allows}\label{sec:reveal}

Let $X$ be a continuous adapted process with values in $\R^d$ on a
filtered probability space satisfying the usual conditions. Fix a horizon
$H>0$. A randomized stopping time may use a sequence of independent
uniform random variables available at time zero and independent of the
underlying filtration. We allow a product extension with further independent
random variables. Write $\T(\mu)$ for these stopping times with
prescribed law $\mu$ on $[0,H]$. Put
\[
 D=\{t:\mu(\{t\})>0\},\qquad p_t=\mu(\{t\}),\qquad
 \mu=\sum_{t\in D}p_t\delta_t+c\nu ,
\]
where $c=\mu(D^c)$ and, when $c>0$, $\nu$ is an atomless probability.
Write $X^t=(X_{u\wedge t})_{0\le u\le H}$, a random element of the space
of continuous paths with the uniform norm.

\begin{theorem}[Revelation with a prescribed time law]\label{th:reveal}
For each $\tau\in\T(\mu)$ and $0<\eps<1$, there are
$\sigma\in\T(\mu)$ and a Borel function
$g:[0,H]\to C([0,H],\R^d)$ such that
\begin{equation}\label{eq:close}
 \E|\sigma-\tau|\le 2H\eps,\qquad
 X^\sigma=g(\sigma)\quad\text{almost surely on }\{\sigma\notin D\}.
\end{equation}
Except on an independent event of probability $\eps$, one has
$\sigma\ge\tau$ and equality whenever $\tau\in D$. At each atom $t$,
the conditional law of $X^t$ given $\sigma=t$ is
\[
 (1-\eps)\law(X^t\mid\tau=t)+\eps\law(X^t).
\]
\end{theorem}

The assertion holds for singular continuous laws. It concerns a class of
execution rules. An independently sampled execution time carries no such
record of the path.

\subsection{Encoding a continuous path after a decision date}

Suppose $c>0$. Let $F$ be the distribution function of $\nu$ and $Q_\nu$
its left quantile on $(0,1)$, with $Q_\nu(0)=0$. Continuity of $F$
gives $F(Q_\nu(u))=u$ for $0<u<1$.

\begin{lemma}\label{lem:tree}
Let $J=[a,b)\subset[0,1)$ have positive length and let $E\in\F_{\ell}$
have positive probability, where $\ell=Q_\nu(a)$. On $E$ one can
schedule a time $\sigma\ge\ell$ with conditional law $Q_\nu(U)$ for
$U$ uniform on $J$. For each $t$, $E\cap\{\sigma\le t\}\in\F_t$ in
the enlarged filtration. The time on $E$ determines $X^\sigma$ almost surely.
\end{lemma}

\begin{proof}
Enumerate the tests $X_q^i\le r$ for rational $q\in[0,H]$, rational $r$
and $1\le i\le d$, repeating every test infinitely often. At a node with
rank interval $J'$ and event $E'$ known by time $\ell'=Q_\nu(\inf J')$,
perform the next test if $q\le\ell'$. Otherwise leave $E'$ intact.
Divide each positive-probability part again using a fresh independent fair
coin. Assign the resulting events consecutive subintervals of $J'$ in a
fixed order, with lengths equal to $|J'|$ times their conditional
probabilities given $E'$. These are deterministic lengths. Every child
event is known by its own left time and its interval has at most half the
parent's length.

The nested intervals determine a limiting rank $U$. At each depth the
probability conditional on $E$ of visiting a node is its interval length
divided by $|J|$. Since the mesh tends to zero, $U$ is uniform on $J$.
The left times increase to $Q_\nu(U)$ almost surely, since a monotone
function has at most countably many discontinuities. The left times,
set to infinity off $E$, are stopping times by the node measurability.
Use their increasing limit as $\sigma$ on $E$.

From $\sigma$ one reads $F(\sigma)=U$, hence all visited nodes outside
the null set of endpoints. For every rational $q<\sigma$, the tests at
$q$ eventually become available, and their recorded outcomes determine
$X_q$. Continuity determines the stopped path, including its endpoint.
Here $\sigma>0$ almost surely on $E$. The decoding is Borel since it
uses countably many interval tests and limits, and may be defined
arbitrarily where these limits fail.
\end{proof}

\subsection{Keeping the execution law unchanged}

\begin{proof}[Proof of Theorem~\ref{th:reveal}]
If $c=0$, on an independent branch of probability $\eps$ resample the
atomic law at time zero and keep $\tau$ on the other branch. Suppose
$c>0$. Partition $[0,1)$ by
\[
 a_j=1-(1-\eps)^j,\qquad J_j=[a_j,a_{j+1}),\qquad j\ge0.
\]
On a branch of probability $1-\eps$ run the original rule. Retain the
atoms. Whenever $\tau\notin D$ and $F(\tau)\in J_j$, assign $J_{j+1}$.
This event is known by $Q_\nu(a_{j+1})$ since
$\tau=Q_\nu(F(\tau))$ almost surely on the diffuse part. Formally one
can intersect the event with $\{\tau\le Q_\nu(a_{j+1})\}$.

On the independent branch of probability $\eps$ select each atom $t$
with probability $p_t$ and otherwise assign $J_0$ with probability $c$.
These choices are independent of $X$ and of the original rule.
Use Lemma~\ref{lem:tree} on each assigned interval. Their unconditional
masses are exactly
\[
 c\eps=c|J_0|,\qquad
 c(1-\eps)|J_j|=c|J_{j+1}|.
\]
The combined diffuse output has law $c\nu$ and hence avoids $D$.
The rank identifies its initial interval as well as every subsequent
node. The atomic mixture has the stated weights. The countably many
stopping rules paste together by the event property in the lemma.

Outside the independent branch we have $\sigma\ge\tau$. Since both
times have the same mean,
$\E|\sigma-\tau|=2\E(\tau-\sigma)_+\le2H\eps$.
\end{proof}

\paragraph{The information carried by the date.}
If the underlying $\F_q$ are countably generated modulo null sets for
rational $q$, the construction also yields classical richness on the
diffuse event. Include the generators at rational dates, including the
original randomization and branch choices at zero, in the repeated tests.
Use one fresh coin per depth, shared by all nodes at that depth.
The realized child records this coin as well. Thus, on $\{\sigma\notin D\}$,
the date determines $A\cap\{q<\sigma\}$ for every such generator $A$
at $q$. A monotone class argument gives the same conclusion for every
$A\in\F_q$, including the added coins. For $A\in\F_t$ take the union
of $A\cap\{q<\sigma\}$ over rationals $q>t$. These events and the
time-zero information generate $\F_{\sigma-}$. Conversely $\sigma$ is
$\F_{\sigma-}$-measurable. Equality of the two trace sigma fields is
understood modulo null sets.

\subsection{An exact decision consequence}

Let $K$ be a compact metric action space. For a bounded continuous reward
$r(t,x,u)$, with $x$ a stopped path and $u\in K$, put
$R_t(u)=r(t,X^t,u)$ and $R_t^*=\max_{u\in K} R_t(u)$. Define
\begin{align*}
 V_0(\tau)&=\max_{u\in K}\E R_\tau(u),&
 V_{\rm time}(\tau)&=\sup_{f}\E R_\tau(f(\tau)),\\
 V_{\rm full}(\tau)&=\E R_\tau^*,&
 V_{\rm mix}(\tau)&=\E[\one_{\{\tau\notin D\}}R_\tau^*]
       +\sum_{t\in D}p_t\max_{u\in K}\E[R_t(u)\mid\tau=t],
\end{align*}
where $f$ ranges over Borel maps into $K$. The last value allows full
observation at diffuse dates and only the timestamp at atoms. A countable
dense subset of $K$ gives measurable arbitrarily accurate maximizers.

\begin{corollary}\label{cor:hybrid}
For $V_{\rm ref}=0$ or $V_{\rm ref}=V_0$,
\begin{equation}\label{eq:hybrid}
 \sup_{\tau\in\T(\mu)}(V_{\rm time}-V_{\rm ref})(\tau)
 =\sup_{\tau\in\T(\mu)}(V_{\rm mix}-V_{\rm ref})(\tau).
\end{equation}
For atomless $\mu$, the right side uses $V_{\rm full}$.
\end{corollary}
\begin{proof}
The inequality from left to right holds for each rule. Fix $\tau$ and
use Theorem~\ref{th:reveal} with $\eps\downarrow0$. For its $\sigma$ the
time and mixed values coincide. Continuity and compactness give
$\E\sup_u|R_\sigma(u)-R_\tau(u)|\to0$ by bounded convergence in
probability. This controls $V_0$ and the full value. The indicator of
a diffuse date changes only on the exceptional branch. The aggregate
change of the optimal atomic terms is bounded by $2\eps\sup|r|$ using
the conditional mixture. Thus $V_{\rm mix}(\sigma)\to V_{\rm mix}(\tau)$.
Taking suprema proves \eqref{eq:hybrid}.
\end{proof}

The policy in this corollary may depend on the rule. If execution could
only be postponed relative to $\tau$, equality of the two time laws
would force $\sigma=\tau$ almost surely. The small probability of an
earlier decision in Theorem~\ref{th:reveal} is essential.

\paragraph{Brownian clocks without external randomness.}
Suppose the underlying process is Brownian motion $W$ in its natural
filtration, $\mu([a,H])=1$ for some $a>0$, and rewards depend only on
$(t,W_t,u)$. Every randomized rule has a nonrandomized counterpart
with exactly the same joint law of $(\tau,W_\tau)$. Indeed the Brownian
bridge $W_t-(t/a)W_a$ on $[0,a]$ is independent of the path from $a$
onwards. Its first coordinate at $a/2$ gives a continuous Gaussian
variable. By applying its distribution function and splitting the
binary digits, generate a fresh bridge with the original bridge law
and independent seeds, all independent of the path from $a$ onwards.
Here one uses that a probability on a continuous path space is a
Borel image of a uniform variable. Run the original rule on the
reconstructed prefix and the actual path from $a$ onwards. This is
adapted because all substitutions are available at $a$ and no decision
occurs earlier. The joint law follows by independence. Thus
\eqref{eq:hybrid} also holds for these rewards with natural Brownian
stopping times on both sides. The substitution need not preserve the
information cost relative to the whole path studied in Section~\ref{sec:info}.

\section{Liquidity allocation with a finite timestamp}\label{sec:finite}

\subsection{Constant-product routes}

For input reserve $x$, output reserve $y$ and fee multiplier
$0<\gamma\le1$, a swap with input $q$ outputs
$\gamma y q/(x+\gamma q)$. The normalized form $a q/(1+bq)$
has $a=\gamma y/x$ and $b=\gamma/x$. Composing two such swaps in
order gives coefficients $(a_1a_2,b_1+a_1b_2)$. Thus a fixed family of
routes without shared pools has total output
\begin{equation}\label{eq:objective}
 f(q,z)=\sum_{i=1}^n \frac{a_i(z)q_i}{1+b_i(z)q_i},\qquad
 q\in K_L=\{q\in\R_+^n:\ \textstyle\sum_i q_i=L\},
\end{equation}
where $L>0$ and $z$ denotes the liquidity state. The inputs are
divisible. The routes execute against the same state. We exclude
fixed costs, integer rounding and repeated use of a pool.

The derivative with respect to $q_i$ is $a_i/(1+b_iq_i)^2$. Strict
concavity for positive coefficients gives the unique optimal split
\begin{equation}\label{eq:water}
 q_i^*(z)=\frac{(\sqrt{a_i(z)/\lambda}-1)_+}{b_i(z)},\qquad
 \sum_i q_i^*(z)=L .
\end{equation}
Indeed the marginal outputs on positive coordinates must agree, and
no unused coordinate may have a larger marginal output. These conditions
suffice by concavity. The sum decreases strictly in $\lambda$ whenever
positive. Each positive pair $(a,b)$ can be realized by a single pool
with reserves $(\gamma/b,a/b)$.

\subsection{The cost of rounding a timestamp}

Consider a $d$-dimensional standard Brownian motion $W$. Let $\tau$ be
uniform on $[1,2]$, sampled independently at time zero and available to
the scheduler. The router sees only the cell containing the actual
execution time $\sigma$, which must also be uniform on $[1,2]$.
Use the Brownian filtration enlarged by the independent variables. Write
$\Phi$ for the standard normal distribution function and set
\[
 X_t^i=\Phi(W_t^i/\sqrt t),\qquad 1\le t\le2,\quad 1\le i\le d .
\]
For each deterministic $t$ the vector $X_t$ is uniform on the unit cube.
Consequently $(\tau,X_\tau)$ is uniform on $[1,2]\times[0,1]^d$.

Use $d+1$ routes, $L=d+1$, $0<\kappa<1/d$ and
\begin{align}
 q_i^*(x)&=1+\kappa(x_i-1/2)\quad(i\le d),&
 q_{d+1}^*(x)&=1-\kappa\sum_{i=1}^d(x_i-1/2),\label{eq:target}\\
 b_i(x)&=1,& a_i(x)&=(1+q_i^*(x))^2.\nonumber
\end{align}
Every coordinate exceeds $1/2$ and the marginal outputs equal one.
Thus \eqref{eq:target} is indeed the optimizer. The diagonal entries
of $-D_q^2 f$ are $2a_i/(1+q_i)^3$, bounded above and below by positive
constants on the compact domain. Taylor's formula on $K_L$ gives
\begin{equation}\label{eq:regret}
 f(q^*(x),x)-f(q,x)\asymp \norm{q-q^*(x)}^2.
\end{equation}
The two comparison constants may depend on $d,\kappa$. Use $N$ equal
time cells on $[1,2]$ and denote the cell index by $C_N$. For a decision
table $u$ with one split per cell, define
\[
 D_\sigma=\E|\sigma-\tau|,\qquad
 B_N(\sigma,u)=\E\big[f(q^*(X_\sigma),X_\sigma)
                         -f(u(C_N(\sigma)),X_\sigma)\big].
\]
Time and output are measured in fixed units. Any fixed positive weights
on the two costs give the same exponents.

\begin{theorem}[Finite precision]\label{th:precision}
Over all randomized stopping times $\sigma$ uniform on $[1,2]$ and all
decision tables,
\begin{equation}\label{eq:precision}
 \inf_{\sigma,u}\{D_\sigma+B_N(\sigma,u)\}\asymp N^{-2/(d+2)} .
\end{equation}
More precisely, for $0<\delta\le1$, put
$B_N^*(\delta)=\inf_{D_\sigma\le\delta,\,u} B_N(\sigma,u)$. Then
\begin{equation}\label{eq:budget}
 c_1(1+N\delta)^{-2/d}\le B_N^*(\delta)+\delta
 \le c_2\{\delta+(1+N\delta)^{-2/d}\}.
\end{equation}
For $\delta_N\to0$, vanishing regret under this timing constraint is
possible exactly when $N\delta_N\to\infty$.
\end{theorem}

\begin{proof}
The time and space derivatives of $(t,w)\mapsto\Phi(w/\sqrt t)$
are bounded on $[1,2]\times\R$. The stopped Brownian isometry between
$\sigma\wedge\tau$ and $\sigma\vee\tau$ gives
\begin{equation}\label{eq:move}
 \E\norm{X_\sigma-X_\tau}^2\le C D_\sigma .
\end{equation}
For cell $j$ let $s_j$ be its midpoint and
$y_j^i=1/2+(u_i(j)-1)/\kappa$ for $i\le d$. For $J=C_N(\sigma)$,
\eqref{eq:regret} and \eqref{eq:move} imply
\[
 \E|\tau-s_J|\le D_\sigma+1/N,\qquad
 \E\norm{X_\tau-y_J}^2\le C(B_N(\sigma,u)+D_\sigma).
\]
By Markov's inequality both errors are at most four times their
respective bounds with probability at least $1/2$. The uniform vector
$(\tau,X_\tau)$ then belongs to a union of $N$ boxes. Comparing volumes
gives
\[
 1/2\le C N(D_\sigma+1/N)(B_N(\sigma,u)+D_\sigma)^{d/2}.
\]
This proves the lower bound in \eqref{eq:budget}. Writing
$z=D_\sigma+B_N(\sigma,u)$ gives $1\le C(Nz+1)z^{d/2}$. Considering
$Nz\ge1$ and $Nz<1$ separately proves the lower bound in
\eqref{eq:precision}.

For the construction take $M=\lceil 2/\delta\rceil$ time blocks of
equal length. If $N<M$, use $\sigma=\tau$ and a constant split. Then
$N\delta$ is bounded. Otherwise put $k=\lfloor(N/M)^{1/d}\rfloor$.
In each block use $k^d$ equal subintervals labelled by the $k^d$
equal subcubes of $[0,1]^d$. If $\tau$ is in a nonfinal block, wait
until $\tau$, observe $X_\tau$, and use fresh randomness to schedule
$\sigma$ uniformly in the subinterval of the next block labelled by
the subcube containing $X_\tau$. If $\tau$ is in the final block,
schedule $\sigma$ uniformly in the first block at time zero. This is
permitted because $\tau$ was drawn at time zero.

Each block has the correct probability and uniform conditional output.
Thus $\sigma$ is uniform and is a stopping time. Except on the last
input block it is later than $\tau$, so equality of means gives
$D_\sigma\le 2/M\le\delta$. The ideal subinterval decoder uses the split
at the centre of its subcube. Its expected regret is at most
$C(k^{-2}+D_\sigma+1/M)$ by \eqref{eq:move}, with the last term for
the exceptional block.

To implement that decoder with exactly $N$ equal cells, order the
subcubes so neighbours in the list share a face. Such a list follows
by induction, reversing the order in alternate slices. Reverse the
entire list in alternate time blocks. Consecutive centres are now at
distance at most $1/k$ even across blocks. An actual cell meets at most
two ideal subintervals in positive length since $Mk^d\le N$. Choosing
either centre increases the bound by at most a constant factor.
As $k^{-2}\le C(1+N\delta)^{-2/d}$, this proves \eqref{eq:budget}.
Take $\delta=N^{-2/(d+2)}$ for \eqref{eq:precision}. The last assertion
follows directly from the two sides of \eqref{eq:budget}.
\end{proof}

The time cost in this result compares two schedules on the same
probability space. It is distinct from the width of a time cell.
The exponent depends on the $d$ independent coordinates of the
optimal split in \eqref{eq:target}.

\section{The value of a signal over a short execution window}\label{sec:local}

We now study a different restriction on information. Time takes values
in $[0,H]$ and $W$ is a standard $d$-dimensional Brownian motion with
independent randomization as above. At execution, the state in
\eqref{eq:objective} is $z=\sqrt h\,W_\tau$, with $h\downarrow0$.
By Brownian scaling this describes shocks accumulated over calendar
times $h t$, with the rule applied to the rescaled process. There is
one common execution time for all routes. Assume $a_i,b_i$ are
bounded above and away from zero on $\R^d$, with bounded continuous
derivatives through order three. This specifies the quotes as functions of the factors without imposing
equilibrium dynamics on the pools.

For a signal sigma field $\G$ define the premium over the best fixed split
\begin{equation}\label{eq:premium}
 \Delta_h(\G,\tau)=
 \E\max_{q\in K_L}\E[f(q,\sqrt h W_\tau)\mid\G]
       -\max_{q\in K_L}\E f(q,\sqrt h W_\tau).
\end{equation}
The conditional objective has a continuous version in $q$, by taking
a countable dense set and using the uniform derivative bound. Write
$\Delta_h^{\rm time}$ for the premium from $\tau$ alone and
$\Delta_h^{\rm full}$ for the premium from observing current quotes.
Observing $W_\tau$ gives the same full value, since it determines the
quotes and these determine the whole objective.

\subsection{Active routes and ties}

Let $q^0=q^*(0)$ and let $\lambda_0$ be the multiplier in
\eqref{eq:water}. Define the active set $A=\{i:q_i^0>0\}$, the tied
set $B=\{i:q_i^0=0,\ a_i(0)=\lambda_0\}$ and the strictly inactive
set $J=(A\cup B)^c$. Put
\[
 D_i=\frac{2a_i(0)b_i(0)}{(1+b_i(0)q_i^0)^3},\qquad
 D_q=\operatorname{diag}(D_i),\qquad
 G=\partial_z\nabla_q f(q^0,0)\in\R^{n\times d}.
\]
Feasible first-order changes with zero linear loss form the cone
\[
 \mathcal C=\{v:\textstyle\sum_i v_i=0,\ v_i\ge0\ (i\in B),\
                                      v_i=0\ (i\in J)\}.
\]
For $y\in\R^n$ let
\begin{equation}\label{eq:psi}
 \Psi(y)=\max_{v\in\mathcal C}
       \{\ip{y}{v}-v^\top D_qv/2\}
 =\frac12\min_{\ell\in\R}
   \left(\sum_{i\in A}\frac{(y_i-\ell)^2}{D_i}
        +\sum_{i\in B}\frac{(y_i-\ell)_+^2}{D_i}\right).
\end{equation}
The second equality follows by solving for the coordinates with a
multiplier $\ell$ on the sum. The resulting sum of coordinates decreases
continuously from positive to negative infinity because $A$ is nonempty.
In particular $\Psi$ is convex and positively homogeneous of degree two.
The optimizing vector has norm at most $C\norm y$.

\begin{theorem}[Conditional routing premium]\label{th:expansion}
For a fixed baseline market, uniformly over all $\tau\le H$ and all
signals $\G$,
\begin{equation}\label{eq:local}
 \Delta_h(\G,\tau)
 = h\,\E\Psi\big(G\,\E[W_\tau\mid\G]\big)+O(h^{3/2}).
\end{equation}
If $\tau$ is independent of $W$, define
$k=\tfrac12\sum_{j=1}^d \partial_{z_jz_j}^2\nabla_q f(q^0,0)$.
Then
\begin{equation}\label{eq:ind}
 \Delta_h^{\rm time}(\tau)=h^2\Psi(k)\Var(\tau)+O(h^{5/2}).
\end{equation}
\end{theorem}

\begin{proof}
We give the error estimate at a tie, where differentiating a fixed
active-set formula would omit a feasible direction. For the general
perturbation framework see Bonnans and Shapiro~\cite{BS}.
Let $P(q)$ be the conditional objective, set
$y=\nabla P(q^0)-\nabla_q f(q^0,0)$ and put
$e=\norm{\nabla^2 P(q^0)+D_q}$. All such objectives have a common
strong concavity constant $\rho>0$ and uniformly bounded third derivatives
in $q$. We first claim
\begin{equation}\label{eq:det}
 \left|\max_{K_L} P-P(q^0)-\Psi(y)\right|
       \le C(\norm y^3+e\norm y^2).
\end{equation}
If $\bar q$ maximizes $P$, the two variational inequalities at $\bar q$
and $q^0$ and strong concavity give
$\rho\norm{\bar q-q^0}\le\norm y$. For sufficiently small $\norm y$,
an originally positive route stays positive and its new marginal output
differs from $\lambda_0$ by $O(\norm y)$. The strict gaps on $J$
therefore persist. Hence $\bar q-q^0\in\mathcal C$. The maximizer in
\eqref{eq:psi} is also a feasible displacement from $q^0$ for small
$\norm y$, since it is $O(\norm y)$. On both displacements the linear
term from $\nabla_q f(q^0,0)$ vanishes. Taylor expansion on these two
competitors proves \eqref{eq:det}. For larger $\norm y$, strong concavity
bounds the gain by $\norm y^2/(2\rho)$, which suffices after increasing
the constant.

Write $Z=W_\tau$ and $m_j=\E[\norm Z^j\mid\G]$. Brownian maximal
moments bound $\E m_j$ uniformly for fixed $j$. Taylor expansion in
$z$ gives
\[
 \norm y+e\le C\sqrt h\,m_1,\qquad
 \norm{y-\sqrt h\,G\E[Z\mid\G]}\le C h m_2.
\]
Testing each quadratic at the other's maximizer gives
$|\Psi(y)-\Psi(y')|\le C(\norm y+\norm{y'})\norm{y-y'}$.
Consequently the expected errors in \eqref{eq:det} and in replacing $y$
by its leading term are $O(h^{3/2})$. For the unconditional problem
$\E W_\tau=0$ by optional sampling. Subtracting its expansion cancels
the common baseline payoff and proves \eqref{eq:local}.

For an independent time, conditionally on $\tau=t$ the shock is
$N(0,htI_d)$. Centering and Taylor expansion give
$y=htk+O(h^{3/2})$ uniformly in $t$ and $e=O(\sqrt h)$.
Unconditionally the corresponding leading term is $h(\E\tau)k$.
Use \eqref{eq:det} again and subtract. Positive homogeneity gives
\eqref{eq:ind}, also when some routes are tied.
\end{proof}

\subsection{A test for the effect of atoms}\label{sec:atom}

Suppose $B=\varnothing$. With $w_i=D_i^{-1}$ on $A$ and zero otherwise,
let
\[
 P_A=\operatorname{diag}(w)-\frac{ww^\top}{\sum_i w_i},
 \qquad M=G^\top P_A G.
\]
By \eqref{eq:psi}, $\Psi(Gz)=z^\top Mz/2$. Write $r$ for the rank of $M$
and $\lambda_1,\ldots,\lambda_r$ for its positive eigenvalues. All
statements below about a positive gap assume $r>0$. For $m=\int t\,\mu(\dd t)$,
optional sampling of $W_t^iW_t^j-t\one_{\{i=j\}}$ yields
\begin{equation}\label{eq:full}
 \Delta_h^{\rm full}(\tau)=\tfrac h2 m\tr M+O(h^{3/2})
 \qquad(\tau\in\T(\mu)).
\end{equation}
In this regime the full leading value depends only on the mean delay.

\begin{proposition}\label{prop:gap}
The difference between the full and time-only coefficients of $h$ is
\[
 L(\tau)=\tfrac12\E\norm{M^{1/2}(W_\tau-\E[W_\tau\mid\tau])}^2 .
\]
If $\mu$ has no positive-time atoms, some rule in $\T(\mu)$ satisfies
$L(\tau)=0$. Otherwise every rule satisfies
\begin{equation}\label{eq:gap}
 L(\tau)\ge c_r\min_{j\le r}\lambda_j
                \sum_{t\in D,\ t>0}t\,p_t^{1+2/r}.
\end{equation}
\end{proposition}
\begin{proof}
The identity is the conditional mean-square decomposition. Apply
Theorem~\ref{th:reveal} to $W$ for the first assertion, using $W_0=0$.
For an atom $t>0$ project $W_t$ onto the $r$ positive eigendirections.
Its unconditional density is at most $(2\pi t)^{-r/2}$. A ball of radius
$c\sqrt t\,p_t^{1/r}$ about the conditional mean on $\{\tau=t\}$ has
unconditional mass at most $p_t/2$ for small enough $c=c(r)>0$.
At least half the atomic mass thus incurs squared projected error at
least $c^2 t p_t^{2/r}$. Sum over atoms.
\end{proof}

An independent clock makes the coefficient of $h$ in the timestamp
premium zero. For an atomless law the same coefficient can reach
$m\tr M/2$. In fact every intermediate value is possible. Mix the
revealing and independent rules using a hidden initial coin with
probability $p$ of the former. Both time laws agree, so the posterior
mean given time is multiplied by $p$ and the premium coefficient by $p^2$.

\section{A bound on the information carried by the clock}\label{sec:info}

A continuous timestamp can in principle carry unlimited information.
We now bound $\I(\tau;W_{[0,H]})$, the relative entropy of the joint
law with respect to the product of its marginals, in nats. For
$R\ge0$ define
\[
 \Gamma_\mu(R)=\sup_{\substack{\tau\in\T(\mu)\\
                      \I(\tau;W_{[0,H]})\le R}}
                 \E\Psi\big(G\E[W_\tau\mid\tau]\big).
\]
The uniform remainder in Theorem~\ref{th:expansion} makes this the
coefficient of $h$ in the optimal time-only premium even if the chosen
rule depends on $h$. Let $Z\sim N(0,I_d)$ and put
\[
 J(R)=\sup_{S:\,\I(Z;S)\le R}\E\Psi(G\E[Z\mid S]),
\]
where the supremum ranges over randomized signals in standard Borel
spaces. This static problem is finite by convexity and quadratic growth.

\begin{theorem}[Information in an execution window]\label{th:info}
Let $\mu$ be atomless and supported on $[a,b]\subset[0,H]$. Then
\begin{equation}\label{eq:bounds}
 a J(R)\le\Gamma_\mu(R)\le b J(R).
\end{equation}
The upper bound holds for arbitrary $\mu$. When $B=\varnothing$ and
$r>0$, for $R>0$ the explicit solution is
\begin{equation}\label{eq:rd}
 J(R)=\tfrac12\sum_{j=1}^r(\lambda_j-\theta)_+,\qquad
 \tfrac12\sum_{j=1}^r\big(\log(\lambda_j/\theta)\big)_+=R .
\end{equation}
At $R=0$ one has $J(0)=0$.
\end{theorem}

\begin{proof}
Assume $b>0$. Optional sampling gives
$\E[W_b\mid\tau]=\E[W_\tau\mid\tau]$. Since $W_b/\sqrt b$ is a standard
Gaussian vector, the data processing inequality and homogeneity give the
upper bound. This argument does not require independence of $\tau$ and
the path.

For the lower bound suppose $a>0$ and draw any admissible signal $S$
at time $a$ using only $Z=W_a/\sqrt a$ and fresh randomness. To transmit
it, map the signal space injectively into $[0,1]$ by a Borel map with
Borel inverse on its range. If $Y$ is the image and $F_Y$ its distribution
function, put
\[
 U=F_Y(Y-)+V\big(F_Y(Y)-F_Y(Y-)\big)
\]
with $V$ independent uniform. Then $U$ is uniform and its quantile
recovers $Y$ almost surely. Schedule $\tau=Q_\mu(U)$ at time $a$.
Since $\mu$ is atomless, $\tau$ recovers $U$ and $S$. The added
randomness is independent given $S$, so
$\I(\tau;W_{[0,H]})=\I(S;Z)$. The future Brownian increments have zero
conditional mean, and hence $\E[W_\tau\mid\tau]=\sqrt a\,\E[Z\mid S]$.
Taking the supremum proves the lower bound. For $a=0$ it is immediate.

For completeness, the calculation of $J$ in the stable case is the
Gaussian reverse water-filling argument of Cover and Thomas~\cite[Chapter 10]{CT}.
Rotate to the eigenbasis and put
$d_j=\E(Z_j-\E[Z_j\mid S])^2$. Independence and the Gaussian upper
bound on entropy at fixed variance give
\[
 R\ge\I(Z;S)\ge\sum_{j=1}^r\I(Z_j;S)
               \ge\tfrac12\sum_{j=1}^r\log(1/d_j).
\]
The last inequality also follows by bounding the conditional entropy
at each signal and applying Jensen's inequality. Independent Gaussian
observations $\sqrt{d_j^{-1}-1}\,Z_j+N_j$ with independent standard
normal noises attain equality for any $0<d_j\le1$. The objective is
$\frac12\sum_j\lambda_j(1-d_j)$. Minimizing the weighted errors under
the logarithmic constraint gives $d_j=\min(1,\theta/\lambda_j)$.
The constraint determines $\theta$ uniquely for $R>0$, proving
\eqref{eq:rd}.
\end{proof}

For atomless laws supported in $[s,s+\eta]$ with $s>0$, the distance
from $\Gamma_\mu(R)$ to $sJ(R)$ is at most $\eta J(R)$. In rank one,
the limiting fraction of the full leading premium is $1-e^{-2R}$.
For instance $R=\log 2$ gives $3/4$. This is a mutual information
constraint, which allows a continuous signal alphabet. At the point
mass $\delta_s$ the timestamp is constant and its premium is zero.
Thus the limit as the window closes differs from the value at zero
width for every positive budget and positive rank.

\section{What changes at a route entry threshold}\label{sec:entry}

Consider a single Brownian factor, and write $v\in\R^n$ for the single
column of $G$. Set $K_+=\Psi(v)$ and $K_-=\Psi(-v)$. The leading full
premium is
\begin{equation}\label{eq:asym}
 \lim_{h\downarrow0}\frac{\Delta_h^{\rm full}(\tau)}h
 =K_-m+(K_+-K_-)U(\tau),\qquad U(\tau)=\E(W_\tau)_+^2 .
\end{equation}
Indeed $\E W_\tau^2=m$ and $\Psi$ is positively homogeneous of degree
two. At a tie, $K_+$ can be positive with $K_-=0$. For example let
only the marginal output of a single tied route $j$ move, with derivative
$v_j>0$. Minimizing the quadratic cost of withdrawing an amount $u$
from the active routes gives cost $u^2/(2\sum_{i\in A}D_i^{-1})$.
Consequently
\begin{equation}\label{eq:effective}
 K_+=\frac{v_j^2}{2\{D_j+(\sum_{i\in A}D_i^{-1})^{-1}\}},
 \qquad K_-=0 .
\end{equation}

\subsection{Extremal rules for finitely many execution dates}

Let $0<t_1<\cdots<t_k$ have respective masses $p_1,\ldots,p_k>0$,
summing to one. A rule chooses at each date which of the surviving paths
to execute. Among the survivors just before $t_i$, let the rule
$\tau^\uparrow$ keep the largest values of $W_{t_i}$ with total
unconditional mass $\sum_{j>i}p_j$. Let $\tau^\downarrow$ do the
reverse. All surviving paths stop at $t_k$.

\begin{proposition}\label{prop:finite}
For this fixed law, the exact range of $U$ is
\[
 [m-U(\tau^\uparrow),\,U(\tau^\uparrow)].
\]
The lower endpoint is attained by $\tau^\downarrow$. In particular, when
$K_+>K_-$ these are the minimizing and maximizing rules in
\eqref{eq:asym}, with $\tau^\uparrow$ giving the maximum.
\end{proposition}
\begin{proof}
It\^o's formula for $x\mapsto x_+^2$ gives
\begin{equation}\label{eq:occupation}
 U(\tau)=\int_0^{t_k}\PP(\tau>t,\ W_t>0)\dd t .
\end{equation}
One can smooth this function first. Its first derivative is continuous
and its weak second derivative is $2\one_{\{x>0\}}$, so there is no
local time term.

Order subprobability measures of equal mass by their upper tails.
Before the first decision the law is Gaussian. Between decisions the
survivor measure is convolved with a centred Gaussian, which preserves
this order by integration of each translated tail. If the pre-decision
measure is $\zeta$ and the mass to retain is $p$, every feasible
post-decision upper tail at $x$ is at most
$\min\{p,\zeta((x,\infty))\}$. Retaining the upper $p$ mass attains
all these bounds simultaneously. The pre-decision measure has a
density because the preceding time step is positive. Induction shows
that $\tau^\uparrow$ maximizes the integrand in \eqref{eq:occupation}
at every intermediate time, even among decisions using the whole past.
Reflection exchanges positive and negative parts and gives the lower
endpoint. An independent initial mixture attains all intermediate values.
\end{proof}

\subsection{Two dates and two different objectives}

For $0<s<t$ take equal probabilities, and write $A_2\in\F_s$ for the
event of continuing to $t$. Put $z=\E[W_s\one_{A_2}]$. The two posterior
means given time are $-2z$ and $2z$, by optional sampling. Thus the
time-only coefficient is $2z^2(K_++K_-)$. Since
$|z|\le\E(W_s)_+=\sqrt{s/(2\pi)}$, its maximum equals
\begin{equation}\label{eq:time2}
 s(K_++K_-)/\pi .
\end{equation}
Both sign rules attain this maximum. A fair coin independent of the
path gives zero.

For $s=1,t=2$, $m=3/2$. Formula \eqref{eq:occupation} yields
\begin{equation}\label{eq:two}
 U(\tau^\uparrow)=\tfrac34+\frac1{2\pi},\qquad
 U(\tau^\downarrow)=\tfrac34-\frac1{2\pi}.
\end{equation}
Indeed, for $1<u<2$ the probability $\PP(W_1>0,W_u>0)$ equals
$1/4+\arcsin(1/\sqrt u)/(2\pi)$ by the angular measure of the
intersection of two half-planes for independent standard normals.
The integral of $\arcsin(1/\sqrt u)$ from one to two equals one by
integration by parts. Before date one the integrand is $1/2$.
The next example separates the two maximizing sign rules in
\eqref{eq:time2} at finite $h$.

\section{A reversal in the three-route market}\label{sec:example}

\subsection{An exact conditional formula}

Use the synthetic quotes of Coulibaly~\cite[Sections 4.2.2--4.2.3]{Thesis}.
The first route is direct, the second uses two pools in series, and the third is an independent route. Their
baseline outputs are
\[
 f_1(q)=\frac{199400q}{100+0.997q},\quad
 f_2(q)=\frac{61009290393q}{30000000+493776.214q},\quad
 f_3(q)=\frac{120138.5q}{80+0.997q}.
\]
Normalize as in \eqref{eq:objective}. Then
$a_3=1501.73125$ and the critical order size is
\[
 L_*=\sum_{i=1}^2\frac{\sqrt{a_i/a_3}-1}{b_i}
     =25.2219048360\ldots .
\]
At $L_*$ the split is $(15.27606859,9.94583625,0)$ to eight decimals.
The third route ties the two active marginal outputs. Let its numerator
vary by the factor $1+\eta\tanh(\sqrt h\,W_\tau)$ with $\eta=0.01$.
Only the output reserve of the third pool varies. All
parameters in the calculation are synthetic.

For any signal $\G$, define $x=\E[\tanh(\sqrt h\,W_\tau)\mid\G]$.
The conditional objective simply multiplies $a_3$ by $1+\eta x$.
Put
\begin{equation}\label{eq:gain}
 D_* = L_*+1/b_1+1/b_2,\qquad
 C_*=\frac{a_3D_*}{1+b_3D_*},\qquad
 r(x)=C_*\big(\sqrt{1+\eta x}-1\big)_+^2 .
\end{equation}
The conditional gain from optimizing instead of using the baseline
split is exactly $r(x)$. Indeed, for an active set $S$ the optimized
output from \eqref{eq:water} is
\[
 \sum_{i\in S}\frac{a_i}{b_i}
 -\frac{(\sum_{i\in S}\sqrt{a_i}/b_i)^2}
        {L_*+\sum_{i\in S}1/b_i}.
\]
For $x\le0$ the third route stays unused. For $x>0$ its marginal
output at zero increases, and the new multiplier lies between $a_3$
and $1.01a_3$, below both $a_1$ and $a_2$. Subtract the two-route
value from the three-route value and use
$\sum_{i=1}^2\sqrt{a_i}/b_i=\sqrt{a_3}D_*$ to obtain \eqref{eq:gain}.
In particular, the correct premium over the optimal fixed allocation is
\begin{equation}\label{eq:exactprem}
 \Delta_h(\G,\tau)=\E r(x)-r(\E x).
\end{equation}
The subtraction matters because an endogenous clock can make the
unconditional mean of the bounded shock nonzero.

\subsection{Opposite rankings}

Retain the two equiprobable dates $1,2$. The rule $\tau^\uparrow$
continues to date two on $W_1>0$, while $\tau^\downarrow$ continues
on $W_1<0$. Write $K=C_*\eta^2/4=2.1055310709\ldots$.
In the notation of \eqref{eq:effective}, $K_+=K$ and $K_-=0$.

\begin{theorem}[Reversal]\label{th:reversal}
For every $h>0$, $\tau^\downarrow$ maximizes the time-only premium
over all randomized rules with this two-date law. Moreover,
\begin{align}
 \Delta_h^{\rm time}(\tau^\downarrow)
       -\Delta_h^{\rm time}(\tau^\uparrow)
      &= (2K/\pi)h^2+O(h^{5/2}),\label{eq:timeorder}\\
 \Delta_h^{\rm full}(\tau^\uparrow)
       -\Delta_h^{\rm full}(\tau^\downarrow)
      &= (K/\pi)h+O(h^{3/2}).\label{eq:fullorder}
\end{align}
Thus the two rankings are strictly opposite for sufficiently small $h>0$.
\end{theorem}
\begin{proof}
Write $p(x)=\tanh(\sqrt h\,x)$ and $g(x)=\E p(x+Z)$ for $Z$ an
independent standard normal. Both functions are odd and increasing.
Moreover, $0<g(x)<p(x)$ for $x>0$. In fact the average of $p(x+z)$
and $p(x-z)$ equals
\[
 p(x)\frac{1-p(z)^2}{1-p(x)^2 p(z)^2},
\]
which is strictly between zero and $p(x)$ for $x>0$ and $z\ne0$.
Put $U=\E|p(W_1)|$ and $V=\E|g(W_1)|$, so $0<V<U$.

For any early execution event $A_1\in\F_1$ of probability $1/2$ the two
posterior means of the bounded shock are
\[
 u=2\E[\one_{A_1}p(W_1)],\qquad
 v=-2\E[\one_{A_1}g(W_1)] .
\]
Oddness and monotonicity imply $|u|\le U$, $|v|\le V$. The upper
and lower half-lines attain $(U,-V)$ and $(-U,V)$, respectively.
By \eqref{eq:exactprem} the time-only premium is the Jensen gap
\[
 J_2(u,v)=\tfrac12(r(u)+r(v))-r((u+v)/2).
\]
Convexity of $r$ makes this gap increasing in the larger argument and
decreasing in the smaller one. Its maximum over the rectangle is
therefore attained at one of these two corners. Since $r$ is strictly
convex on $[0,1]$ with $r(0)=0$,
\[
 r(U)-r(V)\ge r(U-V)>2r((U-V)/2).
\]
It follows that $J_2(U,-V)>J_2(-U,V)$, proving the exact maximization.

Put $c_0=\sqrt{2/\pi}$. Expanding the hyperbolic tangent gives
\[
 U=c_0\sqrt h-\tfrac23c_0 h^{3/2}+O(h^{5/2}),\qquad
 V=c_0\sqrt h-\tfrac53c_0 h^{3/2}+O(h^{5/2}).
\]
For the second expansion use
$\E[\operatorname{sgn}(W_1)W_2^3]=\E|W_1|^3+3\E|W_1|=5c_0$.
The fifth derivatives are bounded and all Gaussian moments are finite.
Now $r'(x)=2Kx+O(x^2)$ for $x\downarrow0$. Integrating over $[V,U]$
and using $r((U-V)/2)=O(h^3)$ proves \eqref{eq:timeorder}.
Equation \eqref{eq:fullorder} follows from \eqref{eq:two},
\eqref{eq:asym} and Theorem~\ref{th:expansion}.
\end{proof}

\subsection{Numerical check}

Let $\phi_t$ denote the $N(0,t)$ density. For $\tau^\uparrow$, the
joint subdensities of the terminal shock $W_\tau$ at dates one and two
are $\phi_1(x)\one_{\{x\le0\}}$ and $\phi_2(x)\Phi(x/\sqrt2)$.
The second follows from $W_1\mid W_2=x\sim N(x/2,1/2)$.
Reflect both arguments for $\tau^\downarrow$ and use $\phi_t/2$ for
an independent fair coin. Integrating \eqref{eq:exactprem} with these
densities gives Table~\ref{tab:check}. The row at zero reports analytical
limits of the normalized quantities.

\begin{table}[htbp]\centering
\caption{Premium per unit $h$ at the third-route threshold. The two
columns in each pair use the same stopping rule.}\label{tab:check}
\small\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{$\tau^\uparrow$}
&\multicolumn{2}{c}{$\tau^\downarrow$}
&\multicolumn{2}{c}{Independent coin}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
$h$ & Time & Full & Time & Full & Time & Full\\
\midrule
$10^{-1}$ & .509945 & 1.380122 & .592429 & 1.048220 & 0 & 1.214974\\
$10^{-2}$ & .648523 & 1.835527 & .661151 & 1.219486 & 0 & 1.527522\\
$10^{-3}$ & .667903 & 1.905495 & .669235 & 1.241317 & 0 & 1.573406\\
$10^{-4}$ & .669961 & 1.913221 & .670095 & 1.243703 & 0 & 1.578462\\
\midrule
$0$ (limit) & .670211 & 1.914254 & .670211 & 1.244043 & 0 & 1.579148\\
\bottomrule
\end{tabular}
\end{table}

At $h=10^{-2}$, stopping early on a positive first shock increases the
normalized timestamp premium from $0.648523$ to $0.661151$, while the
full premium falls from $1.835527$ to $1.219486$. The two clocks agree
on every statistic of the execution date. They differ in the liquidity
states assigned to each date.

\section{Conclusion}

A delay histogram alone cannot determine the value of an execution
timestamp. With a diffuse time law, an adapted rule can reveal the
stopped path while staying close to a reference rule. With finitely many
timestamp cells, the displacement required to communicate a useful
allocation depends on the dimension of the split. At a route entry
threshold even the ranking of two execution rules depends on whether the
router observes time or liquidity.

These results concern policies that may condition the split at execution.
A transaction with immutable amounts has only the fixed-split value in
\eqref{eq:premium}. The numerical example isolates the effect of timing
under specified synthetic quotes. It gives no estimate of realized
on-chain gains.

\end{document}